\documentclass[11pt]{article}
\usepackage[a4paper,margin=21mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\dd}{\mathrm d}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\title{Intrinsic Boundary Rank at Parallel and Perpendicular Fast Glancing in One Relativistic MHD Shock}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
At one exact finite warm shock of ideal relativistic magnetohydrodynamics we prove that fast-magnetosonic glancing need not entail loss of intrinsic physical boundary rank. At the field-parallel tangential direction an isolated ordinary fast double root is certified by exact polynomial elimination; its limiting stable flux hyperplane is transverse to the genuine front jump. At the field-perpendicular direction five advective roots coincide, but a continuous incoming left eigenrow gives a unique stable trace limit for joint angular and complex-frequency approaches. The least singular value in the specified flux-and-displacement norm exceeds $1/21$ at that seam and $1/42$ locally. These are two local certificates in the same shock, not an all-angle or global stability classification.
\end{abstract}

\section{Physical shock and assertion}
We use the physical ideal relativistic magnetohydrodynamic (RMHD) conservation laws and the moving-front jump conditions of Lemoine, Ramos and Gremillet~\cite[Eqs.~(1)--(4), (24)--(28), (57), Appendix A]{lrg}, with the shock-rest downstream placed at \(x>0\). Their scattering study distinguishes enhanced responses from actual determinant zeros; its configurations are not the exact warm shock considered here. We answer a local intrinsic boundary rank question, rather than computing a scattering amplitude in a selected modal basis.

Set the speed of light and particle rest mass to one and absorb \(\sqrt{4\pi}\) into the magnetic field. The metric is \(g=\mathrm{diag}(-1,1,1,1)\); the gas has adiabatic exponent \(4/3\), rest energy \(e=n+3p\), and enthalpy \(w=n+4p\). Its equations are
\begin{equation}\label{eq:cov}
 \partial_\mu N^\mu=0,\quad \partial_\mu T^{\mu\nu}=0,\quad
 \partial_\mu K^{\mu\nu}=0,
 \qquad N=nu,\quad K=u\wedge b,
\end{equation}
where
\[
 T^{\mu\nu}=(w+b^2)u^\mu u^\nu+(p+b^2/2)g^{\mu\nu}-b^\mu b^\nu,
 \qquad b^2=g(b,b),\quad g(u,b)=0.
\]
The flat front is \(x=0\), with flow in the positive \(x\) direction and comoving magnetic field \(b_0e_z\). The two fixed states are
\[
\begin{array}{c|cccccc}
 &n&p&v&\gamma&b_0&B_z=\gamma b_0\\\hline
 1&1&3581/2400&4/5&5/3&1/4&5/12\\
 2&16/5&577/75&5/13&13/12&4/5&13/15
\end{array}
\]
Here \(\gamma=(1-v^2)^{-1/2}\). Direct substitution gives equal normal fluxes
\[
 (N^x,T^{x0},T^{xx},K^{xz})=(4/3,8437/540,37861/2700,1/3)
\]
and zero other normal components on both sides. This is a compressive, positive-pressure shock with fixed frozen-flux ratio $b_0/n=1/4$. The entropy inequality is strict:
\[p_2^3-n_2^4p_1^3=9406725581/87890625>0.\]
For each state put
\[
 C=\frac{4p}{3w},\qquad A=\frac{b_0^2}{w+b_0^2},\qquad F=C+A-CA.
\]
Their respective values are
\[
 (C,A,F)_1=(3581/12543,75/8437,7387/25311),\qquad
 (C,A,F)_2=(577/1911,12/649,613/1947).
\]
In particular $0<A,C,F<1$, $v_1^2-F_1=220301/632775>0$ and $v_2^2-F_2=-54922/329043<0$. Also $C_2>v_2^2$ and $C_2>A_2$.

Write perturbations as \(e^{-i\omega t+ilx+ik_y y+ik_z z}\), with \(\operatorname{Im}\omega>0\). We fix unit tangential wavenumber. At the parallel tag $(k_y,k_z)=(0,1)$ the angle is held fixed. For the perpendicular seam and its joint neighborhood we set
\[
 k_y=\sqrt{1-\zeta^2},\qquad k_z=\zeta,\qquad \zeta\in\R
\]
near zero. This varies only the Fourier direction, not the background field. Seven flux rows will be used throughout:
\[
 G^a=(N^a,T^{a0},T^{ax},T^{ay},T^{az},K^{ay},K^{az})^t .
\]
Let \(z\in\C^7\) denote the perturbed normal flux, \(\eta\in\C\) the front displacement, and brackets denote downstream minus upstream. The intrinsic boundary map sends the decaying normal traces and \(\eta\) to
\[
 [z]+i\eta J,\qquad J=\omega[G^0]-k_y[G^y]-k_z[G^z].
\]
We use Euclidean flux coordinates and give \(\eta\) its usual complex absolute-value norm. In Section~\ref{sec:pencil} we show this is the complete physical boundary map in seven rows, with no independent magnetic constraint omitted.

\begin{theorem}\label{thm}
For the exact physical states above, at all real tangential wavevectors the upstream decaying trace is zero and the downstream decaying flux trace has dimension six in $\operatorname{Im}\omega>0$. At the two specified unit tangential directions:
\begin{enumerate}
\item \textbf{Parallel, $(k_y,k_z)=(0,1)$.} The positive fast branch has an isolated ordinary double spatial root at a real glancing tag $(\omega_{\parallel},l_{\parallel})$, with $1/10<\omega_{\parallel}^2<1/4$. The downstream stable trace has a unique limiting hyperplane from the Laplace half-plane. The intrinsic homogeneous boundary map is an isomorphism at the limit and its least singular value has a strictly positive local lower bound in the fixed direction.
\item \textbf{Perpendicular seam, $(k_y,k_z)=(1,0)$.} The positive fast glancing tag is
\[
 \omega_{\perp}^2=\frac{27461}{140184},\quad \omega_{\perp}>0,\qquad
 l_{\perp}=-\frac{43355}{27461}\omega_{\perp}.
\]
Five advective roots coincide, distinct from the double fast root. The decaying flux trace has a unique limit along every joint approach $(\omega,\zeta)\to(\omega_{\perp},0)$ from $\operatorname{Im}\omega>0$. The limiting homogeneous boundary map has smallest singular value greater than $1/21$, and greater than $1/42$ throughout a sufficiently small joint neighborhood in the upper half-plane, including approaches to the nearby real glancing curve.
\end{enumerate}
Both statements use the same true seven-mode constrained system. The numerical seam constants refer only to the stated Euclidean flux-and-displacement norm; no explicit radius or parallel numerical margin is asserted.
\end{theorem}

\section{Complete constrained normal pencil}\label{sec:pencil}
First use perturbations \((d,q,u_x,u_y,u_z,h_x,h_y,h_z)\) in the rest frame of each background state, where \(d,q\) are density and pressure, \(u_i\) ordinary velocity and \(h_i\) magnetic perturbations. Set \(W=w+b_0^2\) and \(D=\mathrm{diag}(W,W,w)\). The differentials of the physical tensors are
\begin{align*}
 \delta N&=(d,nu_x,nu_y,nu_z),\
 \delta T^{00}&=d+3q+b_0h_z,&
 \delta T^{0i}&=(Du)_i,\\
 \delta T^{ij}&=(q+b_0h_z)\delta_{ij}
      -b_0(h_i\delta_{jz}+\delta_{iz}h_j),&
 \delta K^{0i}&=h_i,\\
 \delta K^{ij}&=b_0(u_i\delta_{jz}-u_j\delta_{iz}).
\end{align*}
These follow from \(\delta u^0=0\), \(\delta b^0=b_0u_z\) at rest and the tensor definitions. Transform each tensor to shock-rest coordinates by the constant Lorentz boost whose \((0,x)\)-block is \(\gamma\left(\begin{smallmatrix}1&v\\v&1\end{smallmatrix}\right)\), with the transverse coordinates unchanged.

At \(\omega\ne0\) the omitted \(x\)-induction equation imposes the algebraic insertion
\begin{equation}\label{eq:insert}
 h_x=-\frac{\gamma}{\omega}
   \bigl(k_yvh_y+k_z(b_0u_x+vh_z)\bigr).
\end{equation}
Indeed \(\delta K^{0x}=h_x\); the omitted equation reads
\(-\omega h_x-k_y\delta K^{xy}-k_z\delta K^{xz}=0\).
Both tangential contributions in \eqref{eq:insert} are needed for the joint angle limit. Let \(a=(d,q,u_x,u_y,u_z,h_y,h_z)^t\). For \(G^0,G^x,G^y,G^z\), denote their linear maps from \(a\) after the insertion by \(U',X',Y',Z'\), respectively. The complete pencil is
\begin{equation}\label{eq:normal}
 M=-\omega U'+lX'+k_yY'+k_zZ',\qquad Ma=0.
\end{equation}
To establish the equivalence with the physical constraint, multiply the retained \(y,z\)-induction equations by \(k_y,k_z\) and add. Their mixed tangential terms cancel by antisymmetry, giving
\[
 -\omega(k_y\delta K^{0y}+k_z\delta K^{0z})
       +l(k_y\delta K^{xy}+k_z\delta K^{xz})=0.
\]
Equation~\eqref{eq:insert} now implies \(l h_x+k_y\delta K^{0y}+k_z\delta K^{0z}=0\), the magnetic divergence equation. This algebra also holds when \(l\) is replaced by \(-i\partial_x\), so it applies to generalized normal modes without division by a spatial root. Conversely all seven rows and the insertion follow from \eqref{eq:cov}. Thus no extra divergence mode belongs to this pencil.

Here is the exact physical determinant, with both tangential variables retained. Define
\[
 \Omega=\gamma(\omega-vl),\qquad K_x=\gamma(l-v\omega),\qquad
 K^2=K_x^2+k_y^2+k_z^2,
\]
and put
\[
 P_{\mathrm{ms}}=\Omega^4-(FK^2+ACk_z^2)\Omega^2+ACk_z^2K^2.
\]
Expansion of \eqref{eq:normal} gives
\begin{equation}\label{eq:det}
 \det M=c_*\Omega(\Omega^2-Ak_z^2)P_{\mathrm{ms}},
 \qquad
 \begin{array}{c|cc}
 &\det X'&c_*\\\hline
 1&7771139144197/1845281250&-297615993389/288000000\\
 2&-11352734393/37791360&-17171522368/140625 .
 \end{array}
\end{equation}
For reproducibility the identity can be checked by constructing the four tensor-row maps from the displayed tensor differentials and substitution \eqref{eq:insert}, multiplying \(M\) by \(\omega\) to clear denominators, and comparing the resulting polynomial determinant with \(\omega^7 c_*\Omega(\Omega^2-Ak_z^2)P_{\mathrm{ms}}\). The companion exact script executes this coefficient identity. The nonzero factors identify the entropy, two Alfv\'en and four magnetosonic roots of the physical dispersion (cf.~\cite[Eq.~(57), Eq.~(A6)]{lrg}). Both normal Jacobian determinants in \eqref{eq:det} are nonzero for all frequencies of this reduction. The flux variable \(z=X'a\) is therefore valid and \(M(X')^{-1}=lI+D_0(\omega,k_y,k_z)\) is a genuine normal matrix pencil.

For comparison with the independent laboratory-primitive certificates, let $\mathbf V$ and $\mathbf B$ be the shock-frame velocity and magnetic field. In that frame
\[
 u=\gamma(1,\mathbf V),\qquad b^0=\gamma\mathbf V\cdot\mathbf B,\qquad
 \mathbf b=\mathbf B/\gamma+\gamma(\mathbf V\cdot\mathbf B)\mathbf V .
\]
The linear transformation from the rest perturbations to laboratory primitives is
\[
 \delta V_x=u_x/\gamma^2,\quad \delta V_{y,z}=u_{y,z}/\gamma,\quad
 \delta B_x=h_x,\quad \delta B_y=\gamma h_y,\quad
 \delta B_z=\gamma(h_z+vb_0u_x).
\]
The omitted induction constraint in these variables reads
\[
 \delta B_x=-\{k_yv\delta B_y+k_z(B_z\delta V_x+v\delta B_z)\}/\omega .
\]
Use $y=(\delta n,\delta p,\delta V_x,\delta V_y,\delta V_z,\delta B_y,\delta B_z)^t$
and let $E$ insert the eliminated component. With $D G^a$ the tensor derivatives in the eight laboratory primitives, the laboratory pencil is
\[
 M_{\rm lab}=(-\omega DG^0+lDG^x+k_yDG^y+k_zDG^z)E,
 \qquad A_x=DG^x E.
\]
Its normal Jacobians at the two states are
\[
 \det A_{x,1}=7771139144197/664301250,\qquad
 \det A_{x,2}=-1918612112417/5441955840.
\]
This is the same physical flux variable $z=A_xy=X'a$, not an identification of the differently normalized primitive vectors. Both matrices are invertible and both reductions give the same flux pencil.
 
For the front \(x=\eta(t,y,z)\), the normal covector \((-\eta_t,1,-\eta_y,-\eta_z)\) gives the exact first variation of the jump law,
\begin{equation}\label{eq:jump}
 [z]+i\eta J=0,\qquad J=\omega[G^0]-k_y[G^y]-k_z[G^z].
\end{equation}
The two retained induction jumps give \([\delta K^{xy}]=-i\eta\omega[B_y]\) and \([\delta K^{xz}]=-i\eta\omega[B_z]\) because the background tangential-tangential induction fluxes vanish. Inserting \eqref{eq:insert} yields
\[
 [h_x]-i\eta(k_y[B_y]+k_z[B_z])=0,
\]
precisely the perturbed continuity of the magnetic field normal to the moving front. The separate \(x\)-induction jump supplies no additional equation since its flat normal flux vanishes identically and the other background fluxes with \(x\)-index have no jump. This proves the required completeness of \eqref{eq:jump}.

\section{Physical root count before taking the limit}
We check the root count in the open Laplace half-plane independently of diagonalizing the repeated eigenvalues. In rest coordinates, the equations on divergence-free magnetic perturbations imply
\begin{align}
 d_t+n\operatorname{div}u&=0,\qquad q_t+(4p/3)\operatorname{div}u=0,\label{eq:symfirst}\\
 Du_t+\nabla q+b_0\nabla h_z-b_0\partial_z h&=0,\\
 h_t+b_0 e_z\operatorname{div}u-b_0\partial_z u&=0.\label{eq:sym}
\end{align}
For the pressure equation, subtract baryon conservation and use the \(z\)-induction equation in the energy equation
\(\partial_t(d+3q+b_0h_z)+\operatorname{div}(Du)=0\).
The momentum row uses \(\operatorname{div}h=0\).
An independent entropy coordinate is \(s=q-(4p/(3n))d\), with \(s_t=0\).

Allow all \(h\) and use the extension of \eqref{eq:symfirst}--\eqref{eq:sym} in variables \((q,u,h,s)\), dividing the pressure row by \(4p/3\). The positive time matrix is
\[
 A^0=\mathrm{diag}((4p/3)^{-1},D,I,1).
\]
Spatial matrices are symmetric: the pressure-velocity blocks are transposes and the momentum-magnetic block in direction \(j\) is \(b_0(e_j e_z^t-\delta_{jz}I)\), the transpose of the corresponding induction block. Its only nonzero \(x\)-speeds are \(\pm\sqrt F\), since the \(u_x,q,h_z\) block has squared speed \(((4p/3)+b_0^2)/W=F\). Under the coordinate boost the time coefficient becomes \(\gamma(A^0+vA^x)>0\), by \(v\sqrt F<1\), and the spatial coefficients remain symmetric. Any physical constrained plane wave solves this symmetric extension; it is not necessary to include its extra divergence direction in the physical pencil. For real \(l,k_y,k_z\) and \(\operatorname{Im}\omega>0\), testing the boosted Fourier system with the complex conjugate amplitude and taking imaginary parts gives a nonzero multiple of the positive time quadratic form unless the amplitude is zero. Hence no physical normal root is real.

At zero tangential wavenumber the seven speeds from \eqref{eq:det} are \(v\) five times and \((v\pm\sqrt F)/(1\pm v\sqrt F)\). All are positive upstream, and exactly one is negative downstream. Accordingly the upstream has no decaying spatial root into \(x<0\), and the downstream has six decaying roots into \(x>0\) (\(\operatorname{Im}l>0\)) and one incoming root in the lower half-plane, counting algebraic multiplicity. Scale the two real tangential wavenumbers continuously from zero. The leading coefficient of the degree-seven determinant is the fixed nonzero normal Jacobian determinant; no roots escape to infinity along this compact path. None crosses the real line by the preceding energy argument, so the counts persist. In flux coordinates the decaying traces are the direct sum of the generalized eigenspaces at the six upper-half-plane roots of the downstream normal matrix.

\section{Parallel direction: certified ordinary glancing}\label{sec:glancing}
Now fix the downstream coefficients and the parallel direction $(k_y,k_z)=(0,1)$ (write $k=1$). In the rest variables let \(\Omega_F(K_x)>0\) denote the positive square root of the larger root in \(Y=\Omega^2\) of
\[
 Y^2-(FK^2+AC)Y+AC K^2=0,\qquad K^2=1+K_x^2.
\]
At \(Y=CK^2\) the left-hand side is \(-AC(1-C)K^2 K_x^2<0\) for \(K_x\ne0\); at \(K_x=0\) the two roots are \(C>A\). The larger root is smooth, strictly separated from the smaller root, and \(\Omega_F\ge\sqrt C\sqrt{1+K_x^2}\). The graph of the physical positive fast branch in shock coordinates is
\[
 \omega(K_x)=\gamma(\Omega_F(K_x)+vK_x),\qquad
 l(K_x)=\gamma(K_x+v\Omega_F(K_x)).
\]
Since \(C>v^2\), the first function is positive everywhere and tends to infinity at either end of the real axis. It attains a minimum at a finite \(K_x\) with \(\Omega_F'=-v\). There, \(l'=\gamma(1-v^2)>0\), so \(\dd\omega/\dd l=0\) in the shock frame. This is a genuine fast normal group-velocity glancing, not a singular eigenvector scaling. The rest frequency is separated from the Alfv\'en and entropy frequencies, by \(\Omega_F\ge\sqrt C>\sqrt A>0\).

For these fixed constants the integer-normalized downstream quartic is
\begin{align}
 P(l,\omega)={}&437316425l^4-893188660l^3\omega-6722175642l^2\omega^2
                  +631077768l^2\notag\\
 &+22324085420l\omega^3-3654902160l\omega-16886341927\omega^4\notag\\
 &+4823160840\omega^2-71788032.\label{eq:quartic}
\end{align}
The rest fast minimum gives a common zero of \(P,P_l\). Its discriminant resultant in \(l\) is a positive constant multiple of \(H(\omega^2)\), where the primitive integer polynomial \(H\) is
\begin{align*}
 H(s)={}&200193514423014226996618163340705792s^5\\
 &+72802411869383567056638507114233856s^4\\
 &+6623592267159235629415610534227968s^3\\
 &-1695499773997033575626927208809472s^2\\
 &-437468746409591646028651177719384s\\
 &-40056976153381865601078974954483.
\end{align*}
Equivalently \(\Res_l(P,P_l)=1504787885757201496103976960000\, H(\omega^2)\). The displayed coefficient signs have exactly one change; thus there is one positive zero of \(H\), counted with multiplicity, since \(H(0)<0\) and its leading coefficient is positive. Direct rational substitution gives \(H(1/10)<0<H(1/4)\). The unique positive frequency of a double magnetosonic root \(\omega_{\parallel}\) then satisfies the stated squared-frequency enclosure, and is a simple zero of the resultant as a polynomial in \(\omega\).

The degree-four polynomial has constant nonzero leading coefficient. At the positive resultant zero the Sylvester matrix for \(P,P_l\) has corank one: at corank at least two all cofactors would vanish and force the derivative of its determinant to vanish, contrary to simplicity. Its corank equals the degree of the gcd of the specialized polynomials. Hence precisely one pair of magnetosonic roots coalesces, with multiplicity two. The common root \(l_{\parallel}\) comes from the fast minimum just constructed. An exact additional check is
\begin{equation}\label{eq:ordinary}
 \langle P,P_l,P_\omega\rangle=(1),\qquad
 \langle P,P_l,P_{ll}\rangle=(1)
 \quad\text{in }\Q[l,\omega].
\end{equation}
Both reduced Gr\"obner bases are \([1]\), as verified by the first script. Equivalently, the independent resultant tests below certify the nonvanishing. Thus the double root is ordinary: \(P_\omega P_{ll}\ne0\) there. In a vertical approach \(\omega=\omega_{\parallel}+i\epsilon\), \(\epsilon>0\), Taylor expansion and the implicit function theorem after setting \(l-l_{\parallel}=\sqrt{\epsilon}\,s\) give
\[
 l-l_{\parallel}=\pm\sqrt{-2i\epsilon P_\omega/P_{ll}}+O(\epsilon).
\]
The coefficients evaluated at the glancing point are real and the ratio nonzero; one root has positive and the other negative imaginary part. No entropy or Alfv\'en root coincides with this glancing normal root, as follows from the rest-frequency separation above. The merging pair thus contains the unique downstream nonstable mode and exactly one stable mode, not a spurious polarization collision.

\subsection{Exact transversality certificate}
The physical jump \(J\) and flux eigenspaces in \eqref{eq:jump} are now available. At \(k=1\), let \(M_e\) be the five by five even block of the downstream laboratory pencil $M_{\rm lab}$, with row and column indices \((1,2,3,5,7)\). The complementary odd $(4,6)$ block is decoupled (both cross blocks vanish by direct tensor differentiation at this direction). Direct differentiation of \eqref{eq:cov} and substitution of the two states give
\begin{align}
 \det M_e&=-\frac{169}{6298560000}(5l-13\omega)P(l,\omega),\notag\\
 J_e&=\left(9\omega/5,\,5841\omega/400,\,0,\,-473/80,\,9\omega/20\right)^T.\label{eq:evendata}
\end{align}
The odd jump components are zero. In the same primitive coordinates, the first row of \(\adj M_e\) paired with \(J_e\) is \(169N(l,\omega)/777600000\), with
\begin{align}
 N={}&1436610175l^4\omega-15015160160l^3\omega^2+765498740l^3\notag\\
 &+56706207558l^2\omega^3-6755642832l^2\omega
 -91364273000l\omega^4+19313123460l\omega^2\notag\\
 &-87125760l+52469964547\omega^5-17767832872\omega^3+266899968\omega.
 \label{eq:num}
\end{align}
An exact elimination check in \(\Q[l,\omega]\), using the polynomials \eqref{eq:quartic}, \eqref{eq:num}, gives
\begin{equation}\label{eq:nonzero}
 \boxed{\langle P,P_l,N\rangle=(1).}
\end{equation}
For reproducibility the first checker derives the genuine pencil from the stress and induction Jacobians, computes \eqref{eq:evendata}--\eqref{eq:num}, and tests that the reduced lexicographic Gr\"obner basis of the three polynomials is exactly \([1]\) over the rationals. It also verifies the shock speeds, the laboratory normal determinants and \eqref{eq:det}, the resultant and its signs, and \eqref{eq:ordinary}. These are exact algebraic equalities/inequalities, not tests at approximate eigenvalues. In particular \eqref{eq:nonzero} certifies \(N(l_{\parallel},\omega_{\parallel})\ne0\); a putative simultaneous zero would contradict the polynomial ideal equality upon evaluation.

\paragraph{Independent rest-frame certificate.}
The second checker starts from the rest-frame variation and Lorentz boost of Section~\ref{sec:pencil}, rather than differentiating laboratory primitives. It eliminates $h_x$ by \eqref{eq:insert}, with $k_y=0,k_z=1$.
The second checker independently obtains \eqref{eq:det}, the same primitive polynomial \eqref{eq:quartic}, the same jump vector \eqref{eq:evendata}, and the discriminant isolation. It computes a distinct even matrix in the rest perturbation coordinates and replaces its first column with the genuine even jump. Denote the primitive polynomial part of the replacement determinant by \(N'\); the denominator is constant. The explicit variable recipes above determine all matrix entries without any primary-source input. In the independent script \(N'\) is calculated afresh, not copied from \eqref{eq:num}. The exact tests in \(\Q[\omega]\) give
\begin{align}
 \deg\Res_l(P,P_l)&=10,\qquad\deg\Res_l(P,N')=16,\notag\\
 \gcd\big(\Res_l(P,P_l),\Res_l(P,N')\big)&=1,\label{eq:gcd}\\
 \gcd\big(\Res_l(P,P_l),\Res_l(P,P_\omega)\big)&=1,\notag\\
 \gcd\big(\Res_l(P,P_l),\Res_l(P,P_{ll})\big)&=1.\notag
\end{align}
If a common finite \((l,\omega)\) existed, both relevant specialized resultants would vanish at the same \(\omega\), contrary to the gcd test. This derives the nonzero cofactor and the ordinary-root conditions by an independently linearized tensor system and a distinct exact elimination method. The rest- and shock-frame perturbation maps induce the same physical flux spaces, although the individual matrix entries and determinants may differ.

At this tag the even determinant vanishes, but its first adjugate row is nonzero by \eqref{eq:nonzero}; hence the even block has rank four. The odd block is invertible by the Alfv\'en separation. Extending the first adjugate row by zeros into the odd rows gives a nonzero left null row at the full parallel pencil with nonzero pairing with the physical jump. This provides the parallel central certificate. No numerical norm estimate analogous to that below is claimed here.

\section{Perpendicular direction: glancing across the seam}
At \(\zeta=0\) the full characteristic determinant reduces to \(c_*\Omega^5 P\), where in this section $P$ denotes the downstream quadratic (not the parallel quartic)
\[
 P=\Omega^2-F(K_x^2+1)
 =-\frac{27461l^2}{140184}-\frac{43355l\omega}{70092}
  +\frac{156859\omega^2}{140184}-\frac{613}{1947}.
\]
Solving \(P=P_l=0\) gives the perpendicular tag in Theorem~\ref{thm}. At that tag
\[
 P_{ll}=-27461/70092<0,\qquad
 P_\omega=88272\omega_{\perp}/27461>0.
\]
Thus the fast branch, with \(\Omega_g>0\), has zero normal group velocity \(-P_l/P_\omega\) and is ordinary glancing. The five advective roots lie at the distinct \(l_a=\omega_{\perp}/v>0\). The two fast roots are isolated from the others.

For the vertical approach \(\omega=\omega_{\perp}+i\varepsilon\), \(\varepsilon>0\), the two fast roots have expansion
\[
 l=l_{\perp}\pm\sqrt{-2i\varepsilon P_\omega/P_{ll}}+O(\varepsilon).
\]
This follows by the implicit function theorem after rescaling \(l-l_{\perp}=\sqrt\varepsilon\,s\); the two leading roots are simple and have opposite nonzero imaginary parts. One root is therefore incoming. At the real central point the full quartic \(P_{\mathrm{ms}}=\Omega^2P\), so its \(\omega\) and second \(l\) derivatives are nonzero there as well. Solving \(P_{\mathrm{ms}}=\partial_l P_{\mathrm{ms}}=0\) gives a real analytic nearby glancing curve for small real \(\zeta\): the Jacobian of the two equations in \((\omega,l)\) is invertible.

For the joint limit choose disjoint small normal-root disks around \(l_{\perp},l_a\). Continuity of polynomial roots (or the argument principle on the disk boundaries) gives exactly two roots in the first disk and five in the second, with multiplicity, throughout a sufficiently small product neighborhood in \(\omega,\zeta\). Its open upper-half-plane portion is connected. No root crosses either disk boundary or the real line, so the number of lower-half-plane roots in the fast disk is locally constant there and equals one by the vertical approach. The unique incoming root \(l_i\) is simple and continuous; its only possible limit at the central tag is \(l_{\perp}\). This reasoning also applies at each sufficiently nearby ordinary glancing tag. It imposes no restriction on relative rates of the imaginary part, real detuning and angular detuning and does not label the five coalescing roots individually.

\subsection{Exact seam transversality and norm}
At the central seam, in the original row and column ordering of Section~\ref{sec:pencil}, the matrix is block diagonal with even indices \((1,2,3,4,7)\) and odd indices \((5,6)\). Direct tensor expansion gives
\[
 \det M_e=-\frac{6739216}{1875}\Omega^3P,\qquad
 \det M_o=\frac{2548}{75}\Omega^2.
\]
Writing \(o=\omega_{\perp}\), the even block at the tag is
\[
\resizebox{\textwidth}{!}{$
 M_e=\begin{pmatrix}
 -47814o/27461&0&-186912o/27461&16/5&0\\
 -103597o/54922&-179733o/27461&-8639488o/82383&8437/225&-304544o/137305\\
 -39845o/54922&-123045o/27461&-197649056o/2059575&649/45&-66560o/27461\\
 0&1&0&-41375048o/686525&4/5\\
 0&0&-46728o/27461&4/5&-47814o/27461
 \end{pmatrix}$}
\]
and tensor substitution gives
\[
 J_g=(9o/5,5841o/400,0,-649/100,0,0,9o/20)^t .
\]
Replace column one of \(M_e\) by \(J_e\). Exact expansion with \(o^2=27461/140184\) gives
\[
 \det(M_e[1\leftarrow J_e])=\frac{664471267916417}{1413949726875}\,o\ne0.
\]
Together with \(\det M_e=0\) and invertibility of the odd block this proves rank six. A direct left-kernel row with fourth component normalized to one is
\[
 v_g=(-50622o/27461,79178o/27461,-84370o/27461,
         1,0,0,404976o/137305).
\]
Multiplication by the displayed even matrix and the odd zero columns verifies \(v_gM=0\). The following exact rational identities and strict inequalities follow immediately from the row and the jump:
\begin{equation}\label{eq:certificate}
 v_gJ_g=\frac{1313}{960},\qquad
 d_g^2:=\frac{|v_gJ_g|^2}{\norm{v_g}^2}
     =\frac{20289391161}{74269456384}>\frac14,\qquad
 \norm{J_g}^2=\frac{14050003171}{166144000}<100.
\end{equation}
An independent companion script directly differentiates the laboratory tensor formulas, using \(u=\gamma(1,V)\), \(b^0=\gamma V\cdot B\), \(b^{\mathrm{space}}=B/\gamma+\gamma(V\cdot B)V\), and eliminates \(\delta B_x\) by the omitted induction equation. Its seven-row determinant prefactors and normal Jacobians differ only by the change of input coordinates. It reproduces the exact row by transpose nullspace elimination, independently of the first-column replacement.

\section{One flux-hyperplane argument for both tags}
We have shown that the central fast root at each tag is isolated as a double root, and that its vertical upper-half-plane split has one root in the lower half-plane. At the parallel direction choose a small disk about $l_{\parallel}$ containing no other normal root. For sufficiently nearby $\omega$ the disk contains exactly two roots with multiplicity. Within the connected small upper half-disk in $\omega$, none can cross the real axis or escape the root disk. The negative-imaginary count there is therefore one by the vertical split. Since the total incoming count is one, the root $l_i$ is simple and converges to $l_{\parallel}$ along all fixed-angle half-plane approaches. At the perpendicular seam the same incoming-root conclusion holds on the joint neighborhood by the two-disk argument above.

In either case take a full seven-row adjugate row of the appropriate pencil at the unique incoming root, chosen nonzero at the central tag. The nonzero cofactor certificates guarantee existence of such a row. Denote it $v$ in either set of input coordinates, with central value $v_*$ (a multiple of the displayed $v_g$ at the perpendicular seam). The row is continuous and nonzero locally. Using the rest-frame pencil and Jacobian $M,X'$ for concreteness (or their laboratory counterparts $M_{\rm lab},A_x$), the left-null equation gives
\[
 vM=0\quad\Longrightarrow\quad vM(X')^{-1}=0
 \quad\Longrightarrow\quad v(-D_0)=l_i v .
\]
This is a left eigenrow in the physical flux coordinates. For every stable generalized normal vector $z$ satisfying $(-D_0-l_s I)^jz=0$, we have $(l_i-l_s)^jvz=0$. Thus all six stable dimensions belong to $\ker v$ and exhaust it; no individual basis of merging modes is needed. The orthogonal projection $I-v^*v/\norm v^2$ converges to that of $\ker v_*$ for every indicated approach.

The upstream decaying trace vanishes. Consequently the limiting homogeneous boundary map at either tag is
\[
 \mathcal B_*:\ker v_*\oplus\C\longrightarrow\C^7,\qquad
 (z,\eta)\longmapsto z+i\eta J_* .
\]
Both certificates give $v_*J_*\ne0$. Applying $v_*$ to the kernel equation yields $\eta=0$, then $z=0$; equal dimensions give an isomorphism. The least singular value is therefore positive in the intrinsic Euclidean norm. Locally continuous orthonormal frames of the stable plane follow by projecting a central orthonormal basis and multiplying by the inverse square root of its Gram matrix. The jump is continuous. Thus the parallel margin is positive uniformly on a sufficiently small fixed-direction upper half-neighborhood.
Write $\mathcal B_g$ for the perpendicular central map. For its explicit numerical bound the domain norm is \((\norm z^2+|\eta|^2)^{1/2}\). Decompose \(J_g\) into its stable projection and normal component of magnitude \(d_g\). Five singular values are one; the other two squared singular values are those of a positive two-dimensional Gram matrix with trace \(1+\norm{J_g}^2\) and determinant \(d_g^2\). (If the stable projection vanishes, choose any five stable basis vectors.) Hence
\[
 \sigma_{\min}(\mathcal B_g)^2
 \ge \min\left(1,\frac{d_g^2}{1+\norm{J_g}^2}\right)
 >\frac1{404}>\frac1{441}.
\]
Projection continuity permits continuous local orthonormal bases (project a central orthonormal basis and multiply by the inverse square root of its Gram matrix). As \(J\) is continuous, the boundary singular values in these frames extend continuously, so \(\sigma_{\min}>1/42\) on a sufficiently small joint neighborhood in the upper half-plane. These complete the perpendicular estimates of Theorem~\ref{thm}. The local positivity also transfers to any fixed positive-definite physical primitive norm: \(X'\) is uniformly invertible, the insertion is bounded with inverse given by coordinate deletion, and the lab/comoving linear coordinate change is invertible. The numerical constants need not transfer. For any fixed $k>0$ parallel to the magnetic field, homogeneity reduces the frequency to $\omega/k$ with a finite nonzero rescaling of front amplitude; the parallel positivity conclusion is invariant under that rescaling.

\section{Scope and reproducibility}
The fixed warm perpendicular shock admits nonvanishing physical rank at a genuine fast glancing point in each of the two tested tangential directions. At the field-parallel direction the certificate is local at fixed angle; at the field-perpendicular seam it is joint in angle and complex frequency despite fivefold advective degeneracy. The proofs do not connect the two neighborhoods or establish what happens at intervening angles, other frequencies, or under a tilt of the background field. They disprove the universal inference from fast glancing alone to rank loss, not the resonances observed in other configurations of \cite{lrg}. No global uniform Kreiss--Lopatinskii condition, nonlinear stability, radiation-MHD, particle acceleration or observational claim follows.

Four standalone exact diagnostics are preserved unmodified in the source archive, with full reproducibility instructions. For the parallel tag the laboratory tensor script derives the polynomial ideal certificates and the rest-frame script independently checks resultant gcds. For the perpendicular tag the rest-tensor script checks the full two-angle determinant and exact cofactor norm, while the lab script independently checks the central null row. All use rational or symbolic arithmetic rather than a sampled floating-point eigensolver. They support the explicit identities; the continuum root count and shared flux-hyperplane proof establish the limiting rank.
\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, verification and manuscript preparation. The AI assistant contributed to mathematical arguments and drafted most of the manuscript. The companion verification scripts are retained with the reproducible source.

\end{document}